\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=6.16in,textheight=8.94in,top=1.06in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.91]{inconsolata}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{16344C}
\definecolor{accent}{HTML}{006763}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Two-sided finite-prime approximation to real CM elliptic periods},
  pdfauthor={Mick Darling},pdfsubject={Diophantine approximation and elliptic curves}]{hyperref}
\pdftrailerid{}
\titleformat{\section}{\Large\bfseries\color{ink}}{\color{accent}\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{4pt}
\setlist[enumerate]{leftmargin=1.8em,topsep=4pt,itemsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}\newcommand{\ii}{\mathrm i}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\err}[2]{\left|#1-\frac{p}{#2}\right|}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ord}{\mathcal O}

\newcommand{\partS}{s_S}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{23}{26}\selectfont\bfseries\color{ink} Two-sided finite-prime approximation\\
to real CM elliptic periods\par}
\vspace{10pt}
{\large Mick Darling}\quad\textperiodcentered\quad Dollhouse Research\\[3pt]
{\small\href{https://orcid.org/0009-0008-7116-1393}{ORCID 0009-0008-7116-1393}\quad\textperiodcentered\quad 12 December 2026}
\end{center}
\noindent{\color{accent}\rule{\linewidth}{.7pt}}
\begin{list}{}{\leftmargin=1.25em\rightmargin=1.25em\topsep=5pt}
\item\small
\textbf{\color{ink}Abstract.}
For a nonzero real CM period $x$ as specified below, each finite set of primes
$S$ and each $\eps>0$, we prove that for every sufficiently large written
denominator $q\in\N$ and every nonzero integer $p$,
\[
  \err{x}{q}>\partS(\abs p)\,\partS(q)\,q^{-(2+\eps)},
  \qquad \partS(n)=\prod_{\ell\in S}\ell^{v_\ell(n)}.
\]
Chudnovsky and Chudnovsky proved ordinary irrationality exponent two for
nonzero real periods of CM elliptic curves over $\Q$ with a specified nonzero
rational invariant differential \cite[Theorem A]{cc}. We adapt Yu's two-sided
determinant argument for $\pi$ \cite{yu-base,yu} and our earlier lemniscate
construction \cite{omega} to the Chudnovsky--Chudnovsky origin chart, proving
in Lean a finite-prime lower bound involving the full $S$-parts of both
numerator and denominator. The $S$-unit inequality and exponent one for
written denominators $b^n$ in every integer base $b\ge2$ follow. Our Lean
interface takes a rational elliptic Weierstrass equation, a pointed
holomorphic additive map on its complex points distinct from every integer
multiplication, and a closed admissible cycle with nonzero real integral for
a nonzero rational multiple of the invariant differential.
\end{list}
\section{Introduction}\label{sec:intro}
Suppose a rational approximation is written with $q=2^n$. The factor
$s_{\{2\}}(q)=q$ saves an entire power of $q$ in the lower bound. If, in
addition, $\abs p=3^m$, taking $S=\{2,3\}$ saves a further factor $\abs p$.
Near $x\ne0$ this is comparable to $q$. The two savings together force
$|x-p/q|>q^{-\eps}$ eventually, however small the fixed $\eps>0$.

Ordinary irrationality exponent two for these periods is due to Chudnovsky
and Chudnovsky \cite[Theorem A, \S1.3 and \S\S13--17]{cc}. Even the first
saving above needs additional information. In the notation of Amou and
Bugeaud \cite[Definition 1 and Theorem 2]{ab}, take $v_1=v_b=v'_b=1$.
For a prescribed base $b$ this gives uncountably many numbers with
ordinary exponent two and written base-$b$ exponent \emph{two}, since
the latter exponent is $1+v_b$.

The arithmetic question is whether both savings survive in the same
interpolation minor. Yu obtained them for $\pi$ \cite[Theorem 1.1 and
\S\S3--4]{yu}, following the base-$b$ result \cite[Theorems 1.1--1.2]{yu-base}.
Our earlier work treats the lemniscate period $\Omega$ and its nonzero
rational multiples \cite[Theorems 5, 6 and 10]{omega}. The general CM
origin chart changes the pole filtration and the coefficient ring. We
give the two row expansions for that chart and count their labels
simultaneously. The analytic estimate uses the actual approximation
error throughout.

The other question is how to supply the lattice data starting with an
integral on the given equation. Sections~\ref{sec:bridge}--\ref{sec:profile}
assemble the differential, geometric group law and analytic lift with
both arithmetic arguments. Peng \cite{peng} and the Isabelle/HOL
developments \cite{afp,modular} provide important geometric precedents.
Section~\ref{sec:example} checks the interface using Cox's classical
self-isogeny \cite[\S14, (14.10)]{cox} on a rational model.

\newpage
\section{The curve, the integral and the bounds}\label{sec:statements}
Let $E$ be an elliptic Weierstrass equation over $\Q$, so its discriminant
is nonzero. Write $W$ for its base change to $\C$ and $O$ for infinity.
Use the subspace of the one-point compactification of $\C^2$ consisting
of $O$ and the solutions of
\[
 Y^2+a_1XY+a_3Y=X^3+a_2X^2+a_4X+a_6 .
\]
The group law is chord-and-tangent addition. At a point $P$ choose a coordinate
$z_P$ and a denominator $d_P$ from the following table. The form
$\omega_W$ sends a tangent of coordinate velocity $v$ at $P$ to $v/d_P$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Point & $z_P$ & $d_P$ evaluated at $P$\\ \midrule
Affine, $2Y+a_1X+a_3\ne0$ & $X$ & $2Y+a_1X+a_3$\\
Other affine points & $Y$ & $3X^2+2a_2X+a_4-a_1Y$\\
$O$ & $-X/Y$ extended by zero at $O$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Take $\phi:W(\C)\to W(\C)$ with $\phi(O)=O$. Require $\phi$ to be continuous,
given in the local charts by analytic germs, and additive for this group law.
The chart condition means that for each $P$ there is an analytic germ $f$ at $z_P(P)$
such that $z_{\phi(P)}(\phi(Q))=f(z_P(Q))$ for $Q$ near $P$. Require also
\begin{equation}\label{eq:sep}
 \forall n\in\Z\quad\exists P\in W(\C)\qquad \phi(P)\ne[n]P .
\end{equation}
The point may depend on $n$. These are the predicates
\lean{CurveEndomorphism} and \lean{Nonintegral}. This is the CM witness
in the theorem. It need only be defined on the complex points.

Take a continuous $\gamma:\R\to W(\C)$ with $\gamma(0)=\gamma(1)$.
Its density is $D_\gamma(t)=(z_{\gamma(t)}\circ\gamma)'(t)/d_{\gamma(t)}$,
where the chart stays fixed during differentiation. Admissibility on
$[0,1]$ is generated by arcs $[a,b]$, $a\le b$, with this coordinate
derivative at every interior point and interval-integrable density, and by
finite joins of such arcs. Corners are allowed. For $r\in\Q^\times$ and
$x\in\R^\times$ assume the equality in $\C$
\begin{equation}\label{eq:cycle}
             \int_0^1 rD_\gamma(t)\,dt=x .
\end{equation}

\begin{theorem}[Two-sided finite-prime bound]\label{th:main}
Under these hypotheses, for every finite set $S$ of primes and every
real $\eps>0$ there is $Q\in\N$, $Q\ge2$, such that for every
$p\in\Z\setminus\{0\}$ and $q\in\N$ with $q\ge Q$,
\begin{equation}\label{eq:main}
 \boxed{\displaystyle\quad \err{x}{q}>s_S(\abs p)\,s_S(q)\,q^{-(2+\eps)}.\quad}
\end{equation}
This holds both for reduced fractions and for arbitrary written pairs.
\end{theorem}
For $n\ge1$ we use $v_\ell(n)$ for the exponent of $\ell$ in $n$.
The definition \lean{smoothPart} filters a finite set of natural numbers
to primes and keeps the full powers. There is no uniformity in $S$.
Different, even overlapping, finite prime sets on the two sides follow
by taking their union. The estimate concerns one real error. It prescribes
no general $\ell$-adic targets. The analogy with Ridout \cite{ridout}
is in the factors for zero and infinity at the finite places. The classical
theorem for algebraic targets does not apply to a nonzero elliptic period
of this kind.

\newpage
\section{Consequences and the ordinary exponent}\label{sec:consequences}
Here $\N$ includes zero. Define $\mu_b^{\rm wr}(x)$ as the supremum of
positive real $\nu$ for which, for every $N\in\N$, some $n\ge N$ and
$p\in\Z$ satisfy $\abs{x-p/b^n}<(b^n)^{-\nu}$. In particular the
denominator used to measure the error stays $b^n$ after cancellation.

\begin{corollary}\label{cor:base}
For the data of Theorem~\ref{th:main} the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each finite $S$ and $\eps>0$ there is a $Q\ge2$ such that if
$q\ge Q$, $p\ne0$ and every prime divisor of $\abs p$ and of $q$ belongs
to $S$, then $|x-p/q|>q^{-\eps}$.
\item Fix $b\in\N$, $b\ge2$. For all real $0\le\delta\le1$ and
$\nu>1+\delta$ there is a threshold $Q\in\N$ such that for all
$c,n\in\N$ with $c\ge1$, $q=cb^n\ge Q$ and $c\le q^\delta$,
\[
                        \err{x}{q}>q^{-\nu}\qquad(p\in\Z).
\]
There is no coprimality condition on $c$ and $b$.
\item For every such base, $\mu_b^{\rm wr}(x)=1$.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply \eqref{eq:main} with $\eps/2$ in (i). Its right side is
$\abs{p/q}q^{-\eps/2}$. Along violations with $q\to\infty$ one would
have $\abs{p/q}\ge\abs x/2$ eventually, contradicting the proposed error
$\le q^{-\eps}$. For empty $S$ the support condition forces $q=1$.

Discarding $s_S(\abs p)\ge1$ gives the denominator estimate. This
extends to $p=0$ because $s_S(q)q^{-2-\eps}\le q^{-1-\eps}\to0$
and $x\ne0$. Take $S$ to be the prime divisors of $b$. Then
\[
               s_S(q)\ge b^n=q/c\ge q^{1-\delta}.
\]
Use $\eps=\nu-1-\delta$ to get (ii). With $c=1$, $\delta=0$ this
excludes every exponent above one. In the other direction
$p=\lfloor b^nx\rfloor$ gives error strictly below $b^{-n}$ for every
$n$, proving (iii).
\end{proof}
The argument gives no assertion of optimality for each intermediate
$\delta$, or of normality. These three conclusions and both forms of
Theorem~\ref{th:main} occur together in
\lean{paper_cycle_ridout_of_bare_curve}.

\topic{Ordinary approximation}
Write $\mu(x)$ for the supremum of $\nu>0$ with infinitely many
distinct reduced rationals of denominator $q\ge2$ satisfying
$0<\abs{x-p/q}<q^{-\nu}$. The separate ordinary conclusion is
\[
 x\notin\Q,\qquad \mu(x)=2,\qquad
 \forall\nu>2\ \exists Q\ge2\ \forall p\in\Z\ \forall q\in\N,\quad
 q\ge Q\ \Longrightarrow\ q^{-\nu}\le\err{x}{q}.
\]
The last inequality is weak and covers all written pairs. There is no
numerical threshold or assertion at $\nu=2$. The cycle theorem
\lean{paper_cycle_main_of_bare_curve} uses \eqref{eq:cycle}.
In \lean{paper_period_main_of_bare_curve} one replaces the cycle data
by $x\in r\Per(W)$, where $\Per(W)$ consists of the unscaled integrals
of these closed admissible cycles. Both use the ordinary result of
\cite[Theorems 2.1 and 17.1]{cc}.

\newpage
\section{From the equation to a normalized lattice}\label{sec:bridge}
We now prove Theorem~\ref{th:main}. First we construct the inputs used
by the CM arithmetic. This step also explains why the period has the scale
required by the ordinary theorem. For the classical uniformization
see Milne \cite{milne}.

\topic{Matching the differential}
Set $h=(a_2+a_1^2/4)/3$. The change
$(X,Y)\mapsto (X+h,Y+(a_1X+a_3)/2)$ gives a short model with coefficients
$A_0,B_0\in\Q$ and unit scaling of the differential. We need a pair
$L=(\omega_1,\omega_2)$ with $\Im(\omega_2/\omega_1)>0$ and
$(g_2,g_3)=(-4A_0,-4B_0)$. First match
$j=1728g_2^3/(g_2^3-27g_3^2)$. If $j_0$ were omitted, the reciprocal
of $E_4^3-j_0\Delta_{\rm mod}$ would be a nonzero modular form of weight
$-12$, bounded at the cusp since the denominator tends to one.
Negative-weight vanishing excludes this. The Eisenstein sums of $(1,\tau)$
identify its invariant with the modular quotient. When both target invariants
are nonzero, the ratios $u,v$ of initial to target invariants satisfy
$u^3=v^2$. A scale with square $v/u$ then has fourth power $u$ and
sixth power $v$. At $j=0$ or $1728$ only one root is needed. This gives
\lean{exists_matching_pair_normalized}.

\topic{Projection and integration}
Let $\Lambda=\Z\omega_1+\Z\omega_2$. Off $\Lambda$ put
\[
 X(z)=\wp_L(z)-h,\qquad Y(z)=\tfrac12(\wp'_L(z)-a_1X(z)-a_3).
\]
Extend $\pi_L=(X,Y)$ by $O$ on $\Lambda$. The differential equation and
analytic continuation separate the fibers modulo $\Lambda$. A missing
finite value of $\wp$ would give a bounded entire reciprocal of its
difference from that value. The sign of $\wp'$ selects the ordinate.
The resulting continuous bijection from the compact torus to the curve
is a homeomorphism, giving a covering from $\C$. To compare with the geometric law, move the two arguments of a
generic chord by opposite increments. Differentiation shows both
coordinates of the sum have zero derivative. Comparing increments
along an auxiliary secant extends the identity to exceptional pairs. In particular
$\pi_L(nz)=[n]\pi_L(z)$ for every $n\in\Z$.

For any $z$, the derivative of $z_{\pi_L(z)}\circ\pi_L$ at $z$ is
$d_{\pi_L(z)}\ne0$. At infinity the leading terms $z^{-2},-z^{-3}$ in
a translated variable give derivative one for $-X/Y$. Thus
$\pi_L^*\omega_W=dz$ in the precise sense of \lean{pullback_omega}.
Local inversion gives $u'=D_\gamma$ on each open arc of any continuous
lift $u$. Integration and addition over joins give
\[
 \int_\gamma\omega_W=u(1)-u(0),\qquad \Per(W)=\Lambda .
\]
Indeed closed paths give lattice displacements, and projected straight
segments realize all of them. Hence $x\in r\Lambda$.

\topic{The multiplier}
Lift $\phi\circ\pi_L$ with $F(0)=0$. Chart holomorphy makes $F$ entire.
For $\lambda\in\Lambda$, the continuous difference $F(z+\lambda)-F(z)$
is lattice-valued, hence constant. The derivative $F'$ is periodic and bounded on a
fundamental parallelogram, so $F(z)=\alpha z$ by Liouville. Consequently
$\alpha\Lambda\subseteq\Lambda$. If $\alpha=n\in\Z$, surjectivity and
geometric addition would contradict \eqref{eq:sep}. The lifting argument
alone uses pointed holomorphy. The stated interface also requires additivity.

\newpage
\section{Normalization and a fixed valuation profile}\label{sec:profile}
\topic{A basis for the theta estimate}
For $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in
\mathrm{SL}_2(\Z)$ replace $L$ by
$(d\omega_1+c\omega_2,b\omega_1+a\omega_2)$. This preserves the lattice,
invariants, action and scaled membership. Mathlib's fundamental domain
reduction gives a new ratio $\tau$ with $\Im\tau\ge\sqrt3/2$. In this basis the theta multiplier at $w$ is the Jacobi theta function
evaluated at $w/\omega_1-(1+\tau)/2$ with parameter $\tau$. Its
derivative at zero is the shifted derivative divided by $\omega_1$.
Here $z=\exp(\pi\ii\tau)$ satisfies $\abs z^2\le1/8$. Pairing the terms
of the shifted Jacobi derivative at $-k$ and $k+1$ gives, after removing
a nonzero factor, the sum of $-(2k+1)(-1)^k z^{k(k+1)}$ for $k\ge0$.
The first term is $-1$ and the remaining absolute sum is at most
$\sum_{k\ge1}(3/8)^k=3/5$. This proves simplicity in the chosen basis.
The ordinary conclusion of Section~\ref{sec:consequences} now follows
from \lean{paper_period_main_of_noninteger_CM} in \cite{cc}.

\topic{Integral model}
The written bound is stable under nonzero rational scaling. For
$t=a/b$ with $a\in\Z\setminus\{0\}$, $b\in\N_{>0}$, compare
\[
 \err{ty}{q}=\abs t
       \left|y-\frac{\operatorname{sgn}(a)bp}{\abs a q}\right|.
\]
Each smooth part on the right dominates the original one. Applying the
bound for $y$ with $\eps/2$ absorbs the fixed factor
$\abs t\abs a^{-2-\eps/2}$ for large $q$. Choose $D\in\N_{>0}$ clearing
the short coefficients so $A_*=D^4A_0$, $B_*=D^6B_0$ are integral.
On $\Lambda/D$ it therefore suffices to prove the written bound for
$\xi=x/(rD)$. Orientation, the action and theta simplicity transport under
scaling. The noninteger multiplier is nonreal, since real scalar action
in a real basis has scalar matrix with integral entries. The trace-zero
construction of \cite[Propositions 14.1--14.2]{cc} yields $d\in\N_{>0}$
such that $\ii\sqrt d$ preserves this lattice. Its full basis need not be
rectangular.

\topic{From violations to fixed rates}
Suppose the reduced estimate fails for some $S,\eps$. Choose violations
with $q\to\infty$. Since $|\xi-p/q|\le\abs{p/q}q^{-\eps}$,
the ratios are bounded and tend to $\xi\ne0$. Thus
$\log\abs p/\log q\to1$. Pass to a subsequence on which the shares
$v_\ell(n)\log\ell/\log n$ converge for $n=q,\abs p$ and every $\ell\in S$.
The same limits hold with common denominator $\log q$. Reducedness
separates the positive limits into disjoint sets $P_q,P_p$. Write $V$
for their sum, so $0\le V\le2$. The error is at most
$q^{-2-\eps+V+o(1)}$. Lower the positive limits slightly to fixed rates
$u_\ell\ge0$, losing less than $\eps/4$ in total. With
$U=\sum_{\ell\in P_q\cup P_p}u_\ell$ and $\nu=2+\eps/2-V$, we have
\begin{equation}\label{eq:profile}
 \err{\xi}{q}\le q^{-\nu},\quad
 v_\ell(n)\log\ell\ge u_\ell\log q,\quad
 \nu\ge0,\qquad \nu+U>2
\end{equation}
for unbounded $q$, using $n=q$ on $P_q$ and $n=\abs p$ on $P_p$.
The argument below permits $\nu=0$ and imposes no constraint $U\le1$.

\topic{Order of choices}
Fix this profile before choosing the dimension and scalar parameters
of Section~\ref{sec:compare}. For those data, the interpolation theorem
supplies successive thresholds. Each pair is chosen after the earlier
weights, then the height and the columns are selected. This order permits
two different divisibility tests on a single nonzero determinant.

\newpage
\section{Two expansions of the origin minor}\label{sec:minor}
Use $h_*(X)=X^3+A_* X+B_*$ and choose $a_*\in\Z$ with $h_*(a_*)\ne0$.
The origin chart of \cite[\S3]{cc} has $u=1/(X-a_*)$, $t=Y/(X-a_*)^2$ and
\[
 t^2=F(u)=u+3a_*u^2+(3a_*^2+A_*)u^3+h_*(a_*)u^4 .
\]
Let $P(0)=L_*(0)=0$, $F(P(t))=t^2$ and $L_*'(t)=-1/F'(P(t))$.
Since $F'(0)=1$, formal inversion gives $P,L_*'\in\Z[[t]]$. Thus
$n[t^n]L_*\in\Z$ for $n\ge1$. This permits an integral expansion at the
origin even when the short cubic has no specified rational root.

\topic{Interpolation data}
Take $m$ pairs $(p_i,q_i)$ from \eqref{eq:profile} with $q_i\ge2$ and
$w_i=\lceil\log q_i\rceil>X_0>0$. Put $\wt\alpha=\sum_i w_i\alpha_i$.
Let $K=N^2$ and let $\lambda_j$ enumerate
$\{h+k\ii\sqrt d:0\le h,k<N,\ h,k\in\Z\}$. For the $j$th grid point
the period is $\lambda_j\xi$, while the $i$th center is
$\lambda_jp_i/q_i$. At height $H$ the row and column indices are
\[
\begin{aligned}
 (j,s,\beta)&:\quad v_0s+\wt\beta/\theta<H,\\
 (k,b,\alpha)&:\quad 2w_0(k+2b)+\wt\alpha\le H,\qquad b\in\{0,1\}.
\end{aligned}
\]
Here the degrees are nonnegative integers, $v_0,w_0>0$ and $0<\theta<1$.
The full entry, before clearing, is
\[
 [t^s Z^\beta]\,P(t)^k t^b
 \prod_i\bigl(Z_i+\lambda_jp_i/q_i+L_*(t)\bigr)^{\alpha_i}.
\]
The number of rows is $M$. Under the scalar conditions below, separated
interpolation \cite[Corollary 13.5]{cc}, in the form
\lean{cofinal_full_minors}, supplies successive thresholds on the $w_i$.
Unboundedness in \eqref{eq:profile} meets these and $X_0$. For this fixed
tuple there are arbitrarily large positive integer $H$ with a selection of
$M$ columns whose full formal determinant $\Delta$ is nonzero.

\topic{Clearing}
Truncate $P$ below degree $\lceil H/v_0\rceil$ and $L_*$ in coordinate
$i$ below $T_i=\lceil w_i/(\theta v_0)\rceil$ as in
\cite[Lemmas 15.1--15.2]{cc}. Denote these truncations by $P_0,L_i$.
In the finite jet space, shifting $Z_i$ by the omitted logarithm tail
does not decrease weight since $T_iv_0\ge w_i/\theta$. Ordered by
additive degree, the shift is triangular with diagonal one. All rows at
each center are present, so this change preserves the determinant.
The tail of $P$ is already above the required jet orders. Put
$\ell_i=\operatorname{lcm}(1,\ldots,T_i-1)$, with empty lcm one,
$z_{ji}=\ell_i\lambda_jp_i$ and $G_i=q_i\ell_i L_i$. The cleared entry is
\begin{equation}\label{eq:entry}
 [t^s]\,P_0(t)^k t^b
 \prod_i\binom{\alpha_i}{\beta_i}(z_{ji}+G_i(t))^{\alpha_i-\beta_i}
 \quad\text{in }\ord=\Z[\ii\sqrt d],
\end{equation}
read as zero if some $\beta_i>\alpha_i$. A nonzero determinant term
forces $J_i=\sum_c\alpha_{ci}-\sum_r\beta_{ri}\ge0$. Factoring the row
and column scales gives the exact identity
\begin{equation}\label{eq:clear}
     D_{\rm cl}=\Delta\prod_i(q_i\ell_i)^{J_i}\in\ord\setminus\{0\}.
\end{equation}
This is \lean{map_clearedMinor_det}. Discreteness alone gives
$\abs{D_{\rm cl}}\ge1$. A prime dividing $q_i$ need not divide the
center term, and one dividing $p_i$ need not divide the logarithm term.
The determinant can retain powers that an individual sum loses.

\newpage
\section{Divisibility on the two sides}\label{sec:div}
For a vector of indeterminates or scalars $Z$, write
$B_{\beta,\alpha}(Z)=\prod_i\binom{\alpha_i}{\beta_i}Z_i^{\alpha_i-\beta_i}$
with the zero convention above. The binomial theorem gives the two sums
\begin{align*}
 B_{\beta,\alpha}(z_j+G)
 &=\sum_{\beta\le\tau\le\alpha} B_{\beta,\tau}(G) B_{\tau,\alpha}(z_j)\\
 &=\sum_{\beta\le\tau\le\alpha} B_{\beta,\tau}(z_j) B_{\tau,\alpha}(G).
\end{align*}
Multi-index comparisons are componentwise.
In the first sum attach the coefficient extraction with $P_0^kt^b$ to
$B_{\beta,\tau}(G)$. A row becomes a linear combination of vectors
labelled by $(j,k,b,\tau)$, supported on columns with those pole indices.
In the second sum attach it to $B_{\tau,\alpha}(G)$. Now the vector
depends only on $(s,\tau)$, since the grid center stays in the row scalar.
For instance its $(k,b,\alpha)$ entry is
$[t^s]P_0(t)^k t^b B_{\tau,\alpha}(G)$. In either expansion take all
$\tau\in\N^m$ of weight at most $H$ and extend by zero outside the
indicated range. This produces a fixed label set independent of the column.

\begin{lemma}[Prime powers in the cleared minor]\label{lem:power}
Fix $\ell\in P_q\cup P_p$, and put $n_i=q_i$ on the first side and
$n_i=\abs{p_i}$ on the second. If every injective assignment of labels
on that side with $\beta_r\le\tau_r$ has
\[
             \sum_{r,i}v_\ell(n_i)(\tau_{ri}-\beta_{ri})\ge L ,
\]
for a nonnegative integer $L$, then $\ell^L\mid D_{\rm cl}$ in $\ord$.
\end{lemma}
\begin{proof}
The first expansion extracts the prime powers from $G_i$. The second
extracts them from $z_{ji}$. In each case the row scalar contains the power corresponding
to that row. Multilinearity expands the determinant over assignments.
A zero scalar kills its term, and a repeated label repeats a vector.
Alternation leaves only injections, proving the divisibility term by term.
\end{proof}

\topic{Counting the labels}
Let $T_A(H)=\#\{\tau\in\N^m:\wt\tau\le AH\}$ for a cutoff $A>0$.
The counts of labels with $\wt\tau\le AH$ on the two sides are bounded by
\[
 2K\big(\lfloor H/(2w_0)\rfloor+1\big)T_A(H),\qquad
 \big(\lfloor H/v_0\rfloor+1\big)T_A(H).
\]
Suppose both counts are at most $\eta M$, where $0<\eta<1$. Write
$a=A(1-\eta)$ and $m_0=\sum_r\wt\beta_r/(MH)\in[0,\theta]$.
Every surviving assignment has $\sum_r\wt\tau_r\ge aMH$. Since
$\wt\tau_r\le H$ for the available labels and $w_i>X_0$, we have
$\sum_i(\tau_{ri}-\beta_{ri})\le H/X_0$. Thus
$v_\ell(n_i)\log\ell\ge u_\ell(w_i-1)$ gives
\[
 \log\ell\sum_{r,i}v_\ell(n_i)(\tau_{ri}-\beta_{ri})
 \ \ge\ MH u_\ell(a-m_0-1/X_0).
\]
Use Lemma~\ref{lem:power} with the nonnegative ceiling of this lower
bound divided by $\log\ell$. Distinct rational prime powers are comaximal
in $\ord$ by their integer B\'ezout identities. Their product therefore
divides $D_{\rm cl}$, and the nonzero quotient has absolute value at least
one. No unique factorization in $\ord$ is required.

\newpage
\section{Choosing the parameters and closing the estimate}\label{sec:compare}
For $Y=\log\abs\Delta/(MH)$, \eqref{eq:clear} and the preceding gain give
\begin{equation}\label{eq:lower}
 Y\ge -1+m_0+U(a-m_0)-C_{\rm ar},\qquad
 C_{\rm ar}=\frac{C_{\rm lcm}}{\theta v_0}+\frac{U}{X_0}.
\end{equation}
Indeed $\sum_i J_iw_i\le MH(1-m_0)$ from the column bounds, and
$\log(q_i\ell_i)\le(1+C_{\rm lcm}/(\theta v_0))w_i$ by the lcm estimate.
This is \lean{selected_minor_twosided_lower}. For the same determinant
the upstream \lean{same_minor_paper_upper} gives
\begin{equation}\label{eq:upper}
 Y\le C_{\rm an}+e_H+\max\{-\rho_H,-\nu(a-m_0)\},\qquad
 \rho_H=\frac{\log 2}{4}\frac{\eta^2 M}{H T_A(H)} .
\end{equation}
Here $e_H\to0$ for the fixed tuple,
$C_{\rm an}=C_* K/(2w_0)+(\nu+\log(4\sqrt{1+d}\,R_*K))/X_0$,
where $R_*\ge1$ is the grid radius coefficient and $C_*\ge0$ the
corresponding analytic cost, fixed before $m$. The printed
\cite[Theorem 16.3]{cc} uses $\nu>2$. The ancillary Lean estimate
accepts $\nu\ge0$, exactly what the displacement
$\abs{\lambda_j(p_i/q_i-\xi)}\le\sqrt{1+d}\,N e^{\nu-\nu w_i}$
provides. Using $\nu+U$ for that displacement would be unjustified.

\topic{Simultaneous choice}
Put $\sigma=\nu+U>2$. Choose rational $\theta,A,B,C$ and real $0<\eta<1$ with
$0<\theta<a<A<B<C\theta$, $C>1$, $CB<1$ and
$g=\sigma(a-\theta)-(1-\theta)>0$. To see the room, take $\theta<1$
near one so that $(1-\theta)/(\sqrt\theta-\theta)=1+1/\sqrt\theta<\sigma$.
Take $A<B<\sqrt\theta$ close to $\sqrt\theta$, then
$B/\theta<C<1/B$ and $\eta>0$ small. Set
\[
 K=\lfloor\sqrt{C^m}\rfloor^2,\qquad w_0=B^{-m},\qquad
 v_0=4K\theta^m w_0.
\]
Here $C\theta<1$ and $K\theta^m w_0/v_0=1/4$. Simplex counting gives
$M/(HT_A(H))\to K\theta^m/((m+1)v_0 A^m)$ as $H\to\infty$.
Thus the limiting upper bounds on the two label proportions are
\[
  (m+1)(v_0/w_0)(A/\theta)^m,\qquad (m+1)K^{-1}(A/\theta)^m .
\]
They tend to zero with $m$ because $CA<1$ and $A<C\theta$. Meanwhile
the limit of $\rho_H$ grows as a positive constant times
$(B/A)^m/(m+1)$, and $1/v_0,K/w_0\to0$. Choose $m$ large, then
$X_0$ large, then the tuple and a cofinal $H$. Both counts now meet
the $\eta M$ bound and $C_{\rm ar}+C_{\rm an}+e_H<\min(g,\rho_H-1)$.

\topic{Contradiction}
The displacement branch contradicts \eqref{eq:lower} since
$\sigma(a-m_0)-(1-m_0)\ge g$. The collision branch contradicts it
since $m_0+U(a-m_0)\ge0$. This proves the reduced estimate for $\xi$.

For $(p,q)=k(p',q')$ with $k\ge1$ and $(p',q')$ reduced, the right
side gains the factor $s_S(k)^2 k^{-2-\eps}\le k^{-\eps}$.
If $q'$ stays below the reduced threshold, irrationality of $\xi$ from
\cite{cc} gives a positive gap to all such rationals, whereas violations
would force $p/q\to\xi$. This gives the written bound. Rational scaling
returns to $x$ and proves Theorem~\ref{th:main}.\hfill$\square$

\newpage
\section{A circuit and an explicit endomorphism}\label{sec:example}
Consider the rational equation $Y^2=X^3-4X^2+2X$ with model
discriminant $512$. Its CM order has discriminant $-8$. Put
$r_0=2+\sqrt2$, $k=\sqrt2-1$ and use the modulus convention
\[
 K(k)=\int_0^{\pi/2}\frac{dt}{\sqrt{1-k^2\sin^2t}},
 \qquad R=\frac{2K(k)}{\sqrt{r_0}}.
\]
For $0<t<\pi$ set $D(t)=\sqrt{1-k^2\sin^2t}$ and take
\[
 X=\frac{r_0}{\sin^2t},\qquad
 Y=-\frac{r_0^{3/2}\cos t\,D(t)}{\sin^3t}.
\]
The endpoints are $O$. This parametrization is periodic of period $\pi$,
and the loop uses $t=\pi u$ on $0\le u\le1$. The pullback of the
canonical differential is $dt/(\sqrt{r_0}D(t))$, using the complementary
charts at the turning point and infinity. Integration yields $R$.
The half-open traversal $[0,\pi)$ maps bijectively to the identity component
of the real locus. The increasing real lift cannot return to $O$ before
the end, so $R$ is least among positive real periods even when all complex
cycles are allowed. The separate rectangular lattice calculation gives
\[
 \Per(W)=R(\Z+\ii\sqrt2\,\Z),\qquad
 \Per(W)\cap\R=R\Z,\qquad
 \{\alpha:\alpha\Per(W)\subseteq\Per(W)\}=\Z[\ii\sqrt2].
\]

\topic{An independent check of the definitions}
David Cox \cite[\S14, (14.10)]{cox} gives the classical self-isogeny.
Changing coordinates by $X'=3X/2-2$, $Y'=2(3/2)^{3/2}Y$ gives
$(Y')^2=4(X')^3-30X'-28$. On our model Cox's formula, with
$\sqrt{-2}=\ii\sqrt2$, reads
\begin{equation}\label{eq:iso}
 \phi(X,Y)=\left(-\frac{X^2-4X+2}{2X},
    \frac{\ii}{2\sqrt2}\frac{(X^2-2)Y}{X^2}\right)\qquad (X\ne0).
\end{equation}
Send $O$ and $(0,0)$ to $O$. The kernel consists exactly of these two
points. The coefficients lie in $\Q(\sqrt{-2})$, although the kernel is
rational. Degree two follows classically in characteristic zero. The Lean
statements concern the map on complex points.

To check the poles put $c=\ii/(2\sqrt2)$. At $(0,0)$ the target
parameter is $Y/(2c(X^2-2))$. At $O$, set $t=-X/Y$ and $u=1/X$.
Invert $u/(1-4u+2u^2)=t^2$ near zero. The target parameter becomes
$-t(1-4u+2u^2)/(2c(1-2u^2))$. The affine germs follow by local inversion
in the nonsingular charts. For a generic line $Y=mX+b$, $b\ne0$,
Vi\`ete's identities give a common image line of slope $-2c(m-2/b)$.
Kernel translation and cancellation with an auxiliary point extend
additivity. The point $(r_0,0)$ has order two and maps to $(0,0)$,
which separates $\phi$ from every integer multiplication. Duplication
gives $\phi^2=[-2]$.

The explicit map proof uses no \lean{scalarMap}, projection or
lattice-action theorem. The arithmetic corollaries then
apply the general bridge with $r=1$ and the preceding loop. Direct differentiation of \eqref{eq:iso} on the regular affine chart
gives $\phi^*\omega_W=\ii\sqrt2\,\omega_W$, a sign check in prose.
The square relation alone does not choose a sign, and the formalization asserts
no equality with the separately descended map \lean{sqrtNegTwo}.

\newpage
\section{Related work and scope}\label{sec:scope}
The determinant proof for $\Omega$ by Gregory Chudnovsky \cite{gc}
uses a special half-period. The CM argument of Chudnovsky and Chudnovsky
\cite[\S1.1 and \S\S13--17]{cc} supplies the origin interpolation,
nonvanishing, truncation and analytic bounds used here. Our divisibility
argument follows the two row expansions of Yin-Kai Yu
\cite[Lemmas 3.1--3.2 and Proposition 3.3]{yu} and the earlier elliptic
construction \cite{omega}. The additional work is to obtain both
divisibilities in the quadratic order for the selected origin minor with
one choice of parameters. Our work on $\pi$ \cite{pi} and imaginary-quadratic
angles \cite{angles} gives related restricted-denominator constructions.
The determinant code builds on the arctangent construction. The parameter
and reduction arguments follow the lemniscate proof \cite{omega}.

Sean Litsey \cite{litsey} obtains an ordinary upper bound of three for
real elliptic periods in a setting including curves without CM.
Robert Kadlec proposes a conditional transfer program for periods of the
second kind \cite{kadlec-second} and studies ordinary exponents for CM
periods and beta values \cite{kadlec}. Shawn Krisman's work includes a formal transcendence
result for periods \cite{schneider} and a denominator estimate for
rational logarithms \cite{krisman}. These address different quantities
or targets. We make no claim to publication priority.

Tianyi Peng's Lean~4 repository of 5 September 2026
\cite[commit \texttt{9e5f05a1}]{peng} already contains lattice
$j$-surjectivity, uniformization, and scalar lifting for rational
homomorphisms of lattice curves. The Isabelle/HOL Archive of Formal
Proofs contains elliptic function theory \cite{afp} and surjectivity of
Klein's invariant \cite{modular}. The formal contribution emphasized here
is the composition of the original equation's differential, charts,
geometric group law, actual cycle integral and CM witness with the
two-sided and ordinary arithmetic results. The theorem does not detect
CM from coefficients or address arbitrary algebraic rescaling, complex
targets, quasi-periods or open paths.

\section{Methodology, Tooling, and Verification}\label{sec:methods}
Mick Darling directed the work at Dollhouse Research. A cross-family
multi-agent workflow involving OpenAI Codex, Anthropic Claude and
Google Antigravity supported mathematical development, Lean proof
construction, literature comparison and review. OpenAI Codex drafted
this manuscript. DollhouseMCP supplied portable modular ensembles
\lean{lean4-paper-alignment-redteam} and \lean{hexagon-submission-team},
with the \lean{proof-skeptic} and \lean{research-claims-fact-checker}
roles for critical review. For an overview of the tools, see
\href{https://dollhouseresearch.com/research/mathematical-tooling/}{dollhouseresearch.com/research/mathematical-tooling/}.

Formal soundness rests on the Lean 4.34.1 kernel. The standard axioms are
\lean{[propext, Classical.choice, Quot.sound]}. We use unmodified, pinned
Mathlib and upstream sources. There are zero \lean{sorry} proofs
in the project. The clean project source build retained dependency caches.
The root build completed 6,105 jobs. Its 115 warnings came from upstream
modules. The project files also passed separate strict checks.
Separate \lean{leanchecker -v} kernel replays against cached dependency
objects passed for 38 modules at the parent, the standalone module,
then all 39 modules at revision \lean{51ef01e8}. The two import audits covered different sets of declarations,
894 for the root and 874 for the standalone import. Each declaration
used a subset of the three standard axioms. The trace of 96 project constants covers the
explicit map and its proofs, excluding the arithmetic applications.
Formal checks do not certify prose or attribution. The ancillary files
give the pins, commands, axiom outputs and AI disclosure.

\newpage
\section*{Guide to the Lean sources}\label{sec:guide}
\setlength{\intextsep}{4pt}\setlength{\topsep}{4pt}
For the general results at \lean{51ef01e8}, import \lean{CmPeriodsRidout}.
The namespace for the curve results is \lean{CmPeriodsRidout.CurveBridge}.
The example lies in its subnamespace \lean{SqrtTwo}. To use the explicit
map, also import \lean{CmPeriodsRidout.SqrtTwoRationalIsogeny}.
The root does not import that module.
\begin{center}
\small
\begin{tabular}{@{}p{.34\linewidth}p{.57\linewidth}@{}}
\toprule
Route for $R$ & Restricted and ordinary declarations\\ \midrule
Known rectangular lattice & \lean{R_ridout_unconditional}\\
 & \lean{irrationalityExponent_R_eq_two}\\[2pt]
Descended multiplier & \lean{R_ridout_of_bare_curve}\\
 & \lean{R_main_of_bare_curve}\\[2pt]
Explicit map \eqref{eq:iso} & \lean{R_ridout_of_rational_isogeny}\\
 & \lean{R_main_of_rational_isogeny}\\
\bottomrule
\end{tabular}
\end{center}
The first ordinary declaration returns only the exponent equality. The
other two ordinary declarations give the full conjunction in
Section~\ref{sec:consequences}. All three restricted declarations give
the two-sided, reduced, $S$-unit and fixed-base conclusions.

\topic{The curve argument}
The earlier \lean{paper_cycle_ridout} requires an oriented matching
pair, theta simplicity and a noninteger lattice action. The proof of
Theorem~\ref{th:main} constructs these data. The following results are
in \lean{CurveBridge}.
\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.57\linewidth}@{}}
\toprule
Step & Declaration\\ \midrule
Geometric group law & \lean{project_add_point}, \lean{project_geometricMul}\\
Lift displacement & \lean{integral_eq_displacement}\\
Period groups & \lean{periods_eq_lattice}, \lean{scaled_periods}\\
Scalar lift & \lean{scalar_of_holomorphic}\\
Exclusion of integers & \lean{CurveEndomorphism.noninteger_scalar}\\
Basis reduction & \lean{exists_rebasis_mem_fd}\\
\bottomrule
\end{tabular}
\end{center}
\topic{The arithmetic argument}
The determinant and transfer steps are in \lean{CmPeriodsRidout}.
\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.57\linewidth}@{}}
\toprule
Step & Declaration\\ \midrule
Fixed profile \eqref{eq:profile} & \lean{profiles_of_unbounded}\\
Denominator expansion & \lean{clearedEntry_denominator}\\
Numerator expansion & \lean{clearedEntry_numerator}\\
Lemma~\ref{lem:power}, denominator & \lean{labelled_denominator_power_dvd}\\
Lemma~\ref{lem:power}, numerator & \lean{labelled_numerator_power_dvd}\\
Parameter choice & \lean{exists_scalarData_twoSided}\\
Contradiction & \lean{no_unbounded_twosided_profile}\\
Reduced fractions & \lean{integral_period_ridout_reduced}\\
Written pairs and scaling & \lean{ridout_of_reduced}, \lean{RidoutBound.rat_mul}\\
\bottomrule
\end{tabular}
\end{center}

\topic{Further normalizations}
The root also exposes \lean{ellipticKHalf_eq_scaledLemniscatePeriod}
and the corresponding arithmetic for
\[
 \int_0^1\frac{dt}{\sqrt{1-t^2}\sqrt{1-t^2/2}}=\frac{\Omega}{\sqrt2},
 \qquad
 \Omega=2\int_0^1\frac{dt}{\sqrt{1-t^4}} .
\]
The result \lean{omega3_ridout_unconditional} treats the positive real
period $\int_{-1}^\infty (t^3+1)^{-1/2}\,dt$ of $Y^2=X^3+1$.
Both normalizations have their own lattice proofs.

\newpage
\begingroup
\small
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}